\documentclass[11pt]{amsart}

\usepackage{amsmath,amssymb}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\HK}{e_{\mathrm{HK}}}
\newcommand{\len}{\operatorname{length}}

\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\OO}{\mathcal O}
\newcommand{\m}{\mathfrak m}
\newcommand{\n}{\mathfrak n}
\title[Four-dimensional Hilbert--Kunz multiplicities]{Transcendental Hilbert--Kunz Multiplicities in Dimension Four over Every Prime Field}
\author{requirebuzz}
\begin{document}
\begin{abstract}
For every prime \(p\) and rational \(r>1\), we construct four-dimensional
local domains essentially of finite type over \(\mathbf F_p\), with
residue field \(\mathbf F_p\), whose maximal-ideal Hilbert--Kunz
multiplicities have the form \(A+B\log r\), with \(A,B\) rational and
\(B>0\). The constructions give two separate classes: geometrically
normal isolated Gorenstein local domains and geometrically integral
hypersurface local domains.
\end{abstract}
\maketitle

\begin{theorem}\label{main}
Fix \(k=\mathbf F_p\) for any prime \(p\) and \(r\in\mathbf Q\), \(r>1\).
Each of the following classes contains a four-dimensional local domain
essentially of finite type over \(k\), with residue field \(k\), whose
maximal-ideal Hilbert--Kunz multiplicity is \(A+B\log r\), where
\(A,B\in\mathbf Q\) and \(B>0\):
\begin{enumerate}
\item geometrically normal Gorenstein local domains regular off their
closed point;
\item local rings at the origin of geometrically integral hypersurfaces
in \(\mathbf A^5_k\).
\end{enumerate}
The constants may differ between the two classes. Either multiplicity
is transcendental.
\end{theorem}

For \(q=p^e\), the ideal \(I^{[q]}\) is generated by the \(q\)-th powers
of elements of \(I\). In a \(d\)-dimensional local ring \(R\), for an
\(\m\)-primary ideal put
\[
\HK(I;R)=\lim_{e\to\infty}q^{-d}\len_R(R/I^{[q]}),\qquad
\HK(R)=\HK(\m;R).
\]
For a graded ring with degree-zero field \(k\) and a homogeneous
vertex-primary ideal, the notation refers to localization at the
vertex; the finite lengths are the same as the dimensions over \(k\).

Das, Landsittel and Pham \cite[Theorems A and B]{dlp} study
transcendence of generalized and ordinary ideal multiplicities over
uncountable algebraically closed fields of odd characteristic.
An earlier construction over prime fields \cite{previous} uses a
five-dimensional ring for its homogeneous primary ideal. Caminata
\cite[Theorems A and B, Remark 6.5]{caminata} obtains quadratic
irrationalities from abelian surfaces and explains the use of a finite
hypersurface subring. Truong \cite{truong} constructs a seven-dimensional
hypersurface over \(\mathbf F_2\) with transcendental Hilbert--Kunz
multiplicity and \(F\)-signature. Here a projective bundle supplies
a logarithmic integral, followed by distinct transfers to the
two maximal-ideal settings in Theorem~\ref{main}.

\section{Section ring}
Set \(\ell=4\) for \(p\ne2\), and \(\ell=3\) for \(p=2\). Use the elliptic
curve \(E\) given by \(y^2=x^3-x\) or \(y^2+y=x^3\), respectively, with
point at infinity \(O\). The action of \(\mu_\ell\) is given over a
splitting field by \((x,y)\mapsto(\zeta^2 x,\zeta y)\) or
\((x,y)\mapsto(\zeta x,y)\), respectively; the action is defined as a
group scheme action over \(k\). The bundle \(W=\OO_E(\ell O)\) is
generated by the invariant pencil \((1,x^2)\) or \((1,y)\), since
the second function has a single pole of order \(\ell\).
On \(Y=E^2\), let \(P,Q\) be the projections, and use the additive
line-bundle notation
\[
 U=P^*W,\quad V=Q^*W,\quad D=(P+Q)^*W,\quad
 A_0=aU+bV,\quad A_1=bU+aV,
\]
where \(a>b\ge3\) are integers with \(a/b=r\). Set
\(X=\mathbf P_Y(A_0\oplus A_1)\), with the quotient convention,
and \(L=\OO_X(1)\). We also write \(D\) for its pullback to \(X\).

The bundle \(L\) is very ample: a nonzero block of sections identifies
the base point by the very ampleness of \(A_i\), and the remaining
block identifies the projective fibre coordinate on the same local
chart. Let \(S=\bigoplus_{j\ge0}H^0(X,jL)\). It is standard graded.
To see the needed multiplication surjectivity on an elliptic factor,
work over an algebraic closure, subtract points from one factor
until it has degree two, and apply the base-point-free pencil
sequence with the other factor of degree at least three; the kernel
has positive degree and vanishing \(H^1\). Restore points one by one
with the evaluation sequences and positive-degree vanishing.
K\"unneth and the monomial decomposition of the symmetric powers
give the result for \(L\), and surjectivity descends. The full section
ring is normal by the divisorial-valuation description of the
homogeneous coefficients in \(k(X)[T]\). The same arguments work
after extending the field. Thus \(S\) is a geometrically normal
domain of dimension four, and its punctured cone is the smooth
complement of the zero section in \(L^{-1}\).

Write \((\sigma,\tau)\) for the invariant pencil on \(D\).
A nonzero section \(g\) of \(L-D\) is given in its \(A_0-D\) summand by
\[
 (x(P)-x(Q))^\ell f(P),\qquad f=y\ (p\ne2),\quad f=x\ (p=2).
\]
The difference vanishes along the divisor \(P+Q=O\); its only possible
poles have order at most two on each origin divisor. The factor
\(f(P)\) adds at most three to the pole along \(P=O\), so the displayed
section is allowed by \(a\ge4,\ b\ge3\). Its character is primitive.
Twist the natural linearization of \(L\) by the inverse character;
then \(u_0=g\sigma\) and \(u_1=g\tau\) are invariant degree-one
elements. Put \(Z=\operatorname{div}(g)\sim L-D\).

\section{The primary-ideal calculation}
For \(q=p^e\) put \(M_q=S/(u_0^q,u_1^q)\) and
\(h_i=\len H^i_{S_+}(M_q)\) for \(i=0,1,2\). The sheaf associated
to \(M_q\) is \(\OO_{qZ}\). In degree \(j\) let
\(t=j-q,\ K_j=tL-qD,\ P_j=tL+qD\). The pencil and Cartier sequences are
\begin{align*}
0&\to\OO_X(K_j)\to\OO_X(tL)^2\to\OO_X(P_j)\to0,\\
0&\to\OO_X(P_j)\xrightarrow{g^q}\OO_X(jL)\to
                       \OO_{qZ}(jL)\to0.
\end{align*}
For \(t\ge0\), the pushforward of \(\OO_X(tL)\) is the sum of
\(iA_0+nA_1\) over \(i,n\ge0,\ i+n=t\), with no higher pushforward.
For \(t=-1\) all pushforwards vanish. For \(t\le-2\), relative
duality gives only the first higher pushforward, the sum of
\(-iA_0-nA_1\) for \(i,n\ge1,\ i+n=-t\). In particular
\(H^1(X,tL)\) and \(H^2(X,tL)\) vanish except at \(t=0\), where
their dimensions are two and one.

The saturation quotient identifies \(H^0_{S_+}(M_q)_j\) with the
kernel of \(H^1(X,K_j)\to H^1(X,tL)^2\).
The graded sheaf-cohomology sequence identifies \(H^1_{S_+}(M_q)_j\)
with the kernel of \(H^1(X,P_j)\to H^1(X,jL)\), and identifies
\(H^2_{S_+}(M_q)_j\) with \(H^1(\OO_{qZ}(jL))\).
The latter has dimension \(h^2(X,P_j)\), up to bounded error only at
\(j=0\), by the second displayed exact sequence.
For \(t<0\), \(H^1(X,K_j)=0\) by anti-ampleness of the relevant
summands. For \(t>0\), the relevant summands of \(P_j\) are ample,
so \(H^1(X,P_j)=H^2(X,P_j)=0\). At \(t=0\), the addition map is
isomorphic over its target to a projection, and
\(h^1(Y,qD)=\ell q,\ h^2(Y,qD)=0\). When \(t<0\), negative degree
on the fibres of addition gives \(H^1(X,P_j)=0\).
Duality on \(Y\) computes \(H^2(X,P_j)\) in this range. With
\(B_{in}=h^1(Y,iA_0+nA_1-qD)\), we obtain
\[
 h_0=\sum_{i,n\ge0}B_{in}+O(1),\quad h_1=O(q),\quad
 h_2=\sum_{i,n\ge1}B_{in}+O(1).
\]

Set \(x=i/q,\ y=n/q,\ u=ax+by,\ v=bx+ay\). Under the product
principal polarization, the matrix of \(iA_0+nA_1-qD\) is
\[
 \ell q\begin{pmatrix}u-1&-1\\-1&v-1\end{pmatrix}.
\]
Indeed the pullback of \(W\) by \((c,d)\) corresponds to the
matrix \(\ell(c,d)^{\mathsf T}(c,d)\).
The determinant is the Euler characteristic, also by
\(U^2=V^2=D^2=0,\ UV=UD=VD=\ell^2\) and Riemann--Roch.
A positive-definite matrix gives ampleness: diagonalize by rational
congruence and clear denominators to pull back by an isogeny to an
ample external product up to a numerically trivial twist.
Higher cohomology of the symmetric ample bundle vanishes via
pullback by large multiplication maps prime to \(p\), trace splitting,
and Serre vanishing. A negative determinant forces both the bundle
and its inverse to have no sections, since effective divisors on an
abelian surface are nef by translation. When \(i+n>0\) the
\((1,-1)\) direction is positive. In the rank-one case, the
integer symmetric matrix is \(hww^{\mathsf T}\) for a primitive
integer vector \(w\), so a unimodular congruence reduces it to
\(\operatorname{diag}(h,0)\). The bundle is an external product up
to a \(\operatorname{Pic}^0\) twist, and K\"unneth bounds
\(h^1\) by \(O(q)\) for \(i+n\le q\), since \(|h|=O(q)\).
This includes the negative semidefinite case \(i=n=0\).
For \(i+n\ge q\) both \(u,v\) are at least \(b>2\), so the
matrix is positive definite. Thus
\[
 B_{in}=\ell^2q^2(u+v-uv)_++O(q)
\]
on the relevant bounded scaled domain. All three lower local
cohomology groups have degree support in \([0,2q]\).

Consequently \(h_0,h_2=Cq^4+O(q^3)\), where removing the axes
changes the sum by \(O(q^3)\). Riemann sum error is \(O(q^3)\) by
Lipschitz continuity on the bounded integration domain. The image
of the nonnegative quadrant lies in \(1/r\le v/u\le r\), and the
Jacobian is \(\Delta=a^2-b^2\). Put \(v=su\); then
\begin{align*}
C
 &=\frac{\ell^2}{\Delta}\int_{1/r}^r\int_0^{(1+s)/s}
       ((1+s)u-su^2)u\,du\,ds\\
 &=\frac{\ell^2}{12\Delta}\int_{1/r}^r\frac{(1+s)^4}{s^3}\,ds\\
 &=\frac{\ell^2}{\Delta}
    \left(\frac{(r^2-1)(r^2+8r+1)}{12r^2}+\log r\right).
\end{align*}

Write \(R_0=S^{\mu_\ell}\), over which \(S\) is finite because
character generators have invariant \(\ell\)-th powers.
Choose \(z_1,z_2,z_3\in R_0\) homogeneous and forming a parameter
system on \(S/(u_0,u_1)\). At each step contract the finitely many
top-dimensional minimal primes to \(R_0\); the positive-dimensional
ones do not contract to the vertex. After retaining the inclusion-maximal
contracted primes, form, for each, a product of homogeneous
positive-degree elements lying in all the other primes but not
that prime. Raise the products to a common degree and sum.
Thus this choice works over \(k\) even though it is finite.
Replace the parameters by powers so that
\(c_i=\deg z_i>2+\sum_{j<i}c_j\), and let
\(I=(u_0,u_1,z_1,z_2,z_3)\).

Off the vertex \(M_q\) is a Cohen--Macaulay Cartier thickening.
Successive parameters are regular there: if the next parameter
contained a whole minimal component, the height theorem would
prevent the remaining parameters from cutting it down to the
vertex; apply the argument to successive equidimensional
Cohen--Macaulay punctured loci. At a step with module \(M\) and
parameter \(w=z_j^q\), the degree bound implies that \(w\) kills
all lower local cohomology. Its kernel on \(M\) is exactly
\(H^0_{S_+}(M)\). The multiplication sequence from
\((M/H^0_{S_+}(M))(-c_jq)\) to \(M\) therefore yields
\[
0\to H^i_{S_+}(M)\to H^i_{S_+}(M/wM)\to
 H^{i+1}_{S_+}(M)(-c_jq)\to0\quad(i<\dim M-1).
\]
This proves the degree bounds inductively (each upper bound
increases by \(c_jq\)) and gives the adjacent-sum formula for the
lengths. The corresponding Hilbert series is
\[
(1-T^{c_jq})\operatorname{Hilb}_M+
T^{c_jq}\operatorname{Hilb}_{H^0_{S_+}(M)}.
\]
After the three steps, evaluation at \(T=1\) gives
\(c_1c_2c_3q^3\) times the multiplicity of \(M_q\), plus
\(h_0+2h_1+h_2\). The multiplicity of \(M_q\) is \(qL^2Z\), and
\[
 L^2Z=A_0^2+A_0A_1+A_1^2-(A_0+A_1)D
     =\ell^2(a^2+4ab+b^2-2a-2b).
\]
It follows that
\begin{equation}\label{eq:H}
H:=\HK(IS;S)=
c_1c_2c_3\ell^2(a^2+4ab+b^2-2a-2b)+2C .
\end{equation}

\section{Finite transfers}
For a finite extension \(B\subset C'\) of \(d\)-dimensional local
domains with the same residue field, the primary-ideal multiplicity
transforms by
\begin{equation}\label{eq:rank}
 \HK(JC';C')=[\Frac(C'):\Frac(B)]\,\HK(J;B).
\end{equation}
Indeed clearing denominators gives injections each way between
\(B^h\) and \(C'\), where \(h\) is the generic rank, with cokernels
of dimension at most \(d-1\). Quotient by \(J^{[q]}\) to bound the
two lengths each way with \(O(q^{d-1})\) errors: \(J^{[q]}\)
contains a maximal-ideal power of exponent \(O(q)\), by the
pigeonhole principle, and Hilbert--Samuel bounds apply to the
cokernels. The residue-field degree is one.

Take \(B=k[u_0,u_1,z_1,z_2,z_3]\subset S\).
Since \(S/IS\) is finite-dimensional, lifting a homogeneous
basis and using degree induction proves that \(S\) is finite over
\(B\). Hence \(B\) has dimension four and the kernel from the
five-variable polynomial ring onto \(B\) is a principal height-one
prime. The inclusion into \(S\) remains injective after field extension,
so \(B\) is geometrically integral. Only the vertex of \(S\) lies
over the origin, because \(IS\) is vertex-primary.
By \eqref{eq:rank}, the hypersurface's multiplicity at the origin
is \(H/[\Frac(S):\Frac(B)]\). This proves the hypersurface assertion,
without asserting normality for this hypersurface. Cf.\
\cite[Remark 6.5]{caminata} for the related finite subring construction.

For the other class let \(R=(R_0)_{(R_0)_+}\).
Over a splitting field the action on the punctured cone is free.
Indeed if an element fixes a point of \(Y\), it acts trivially on
the fibres of \(U,V\) because they are generated by invariant
sections. It acts trivially under the natural linearization at
a fixed point of \(X\); the twist then acts faithfully on the
nonzero fibre vectors of \(L^{-1}\). Since \(\ell\) is prime to
\(p\), the quotient is finite \'{e}tale there. Explicitly, separate
orbit points by functions and project to character components to
find a primitive-character element \(w\) nonzero at the point.
After inverting \(w^\ell\), the character components are generated
by powers of \(w\) over the invariants and its equation has
invertible derivative. Thus the punctured spectrum of \(R\) is
smooth, and the generic extension degree is \(\ell\).
The invariant ring is normal and geometrically integral.

By the section-ring correspondence and the pushforward computation,
the intermediate local cohomology of \(S\) comes from
\(H^1(Y,\OO_Y)\) and \(H^2(Y,\OO_Y)\) in degree zero.
The character on \(H^1(E,\OO_E)\) is primitive, being dual to
the character on \(dx/y\) in odd characteristic or \(dx\) in
characteristic two. By K\"unneth the intermediate characters on
\(Y\) are the primitive character twice in degree one and its
square in degree two. Neither character is trivial since \(\ell>2\).
Compute local cohomology with a \v Cech complex on invariant
elements cutting out the vertex; taking invariants is exact.
It follows that \(R\) is Cohen--Macaulay. Its residue field is \(k\);
\eqref{eq:rank} gives \(\HK(IR;R)=H/\ell\).

\section{Selection over the finite field and passage to the maximal ideal}
We use the following elementary selection argument. Work on the
punctured spectrum of a scheme finite over a \(d\)-dimensional
local domain \(R\) of characteristic \(p\), in a situation where
heights agree with those of contractions. Consider \(t\) columns
of sections in a vector bundle whose fibre rank at every
punctured point of height \(h\) is at least \(\min(t,d-h)\).
Let \(Q>1\) be a power of \(p\). Add multiples of the last
column to each of the other columns, using \(Q\)-th powers of
coefficients in \(\m_R\), and discard the last one. These coefficients
can be chosen so that the same bound holds with \(t-1\).

Indeed the only points where losing a rank matters have rank
\(v=d-h<t\). For each \(v\), the closed rank-at-most-\(v\) locus
on the punctured spectrum has no point at height less than \(d-v\).
Its points at height \(d-v\) are therefore among the finitely
many generic points. At such a point the kernel of the column
map is nonzero. A rank loss occurs precisely when this kernel
lies in the hyperplane given by the graph of the chosen coefficients.
This gives a proper affine condition or an empty condition.
Group points with the same contraction and treat the contractions
in reverse inclusion order. Modifying a coefficient by a multiple
of an element in \(\m_R\) and in all previously treated contractions
but not in the current contraction leaves previous choices intact.
The quotient by the current contraction is a positive-dimensional
domain, hence infinite. Each scalar after taking \(Q\)-th powers
varies through an infinite set, so a finite union of proper affine
conditions cannot exhaust the choices. For conditions over field
extensions, take nonzero scalar components of their defining
equations over the contracted residue field. The assertion follows
by induction, yielding one surviving column nonzero at all
punctured points.

\begin{lemma}\label{lem:shift}
Let \(R\) be a Cohen--Macaulay local domain of dimension \(d\ge2\)
essentially of finite type over a perfect field \(k\) of characteristic
\(p\), with residue field \(k\) and smooth punctured spectrum.
Let \(I=(f_1,\dots,f_s)\) be primary at the closed point. Given a
power \(Q>1\) of \(p\) with \(\m^{[Q]}\subseteq\m I\), there is a
finite free normal local domain \(T\) over \(R\) with residue
field \(k\), smooth punctured spectrum, and
\[
 \len_T(T/\n^{[Qq]})=Q^s\len_R(R/I^{[q]}),\qquad
 \HK(T)=Q^{s-d}\HK(I;R).
\]
If \(R\) is Gorenstein then \(T\) is Gorenstein.
\end{lemma}
\begin{proof}
Use the algebra
\[
 T=R[x_1,\dots,x_s]/(x_j^Q+b_j^Qx_j-f_j':1\le j\le s),
 \quad b_j\in\m,\quad f_j'-f_j\in\m^{[Q]}.
\]
It is finite free of rank \(Q^s\) by the monic equations and
local with maximal ideal \(\n=(\m,x_1,\dots,x_s)\), because the
closed fibre is \(k[x_1,\dots,x_s]/(x_1^Q,\dots,x_s^Q)\).
The \(f'_j\) generate \(I\) by Nakayama.
Taking \(q\)-th powers of the equations gives
\(\n^{[Qq]}=I^{[q]}T\): the additional terms lie in
\(\m^{[Qq]}T\subset I^{[q]}T\). This proves the formulas.

Choose the \(b_j\) so any \(c\) of them have common zero locus of
codimension at least \(\min(c,d)\), by avoiding the finitely many
nonclosed minimal primes of previous subsets. Suppose the first
\(i\) equations define a scheme smooth off the closed point.
At a punctured point of height \(h\), at most \(h\) of these
\(b_j\) vanish. The independent Jacobian rows eliminate the
corresponding \(dx_j\) for the coefficients which do not vanish;
the remaining \(c\le h\) rows impose \(c\) independent relations
on the base differentials. Thus these differentials have image
of dimension \(d-c\ge d-h\). Start with columns
\(df_{i+1},dg_1,\dots,dg_M\), where the \(dg_j\) generate the
base differentials. Apply the selection argument. The resulting
column is \(df_{i+1}'\) for a modification by \(\m^{[Q]}\),
because \(Q\)-th powers have zero differential. The new row
\(b_{i+1}^Qdx_{i+1}-df'_{i+1}\) is nonzero in the ambient
cotangent space, proving smoothness for the next stage. Heights
agree under the finite flat maps.

The radical equality \(\sqrt{\m T}=\n\) and freeness make \(T\)
Cohen--Macaulay. Smoothness away from its closed point gives
\(R_1\); the Cohen--Macaulay property gives \(S_2\). By Serre's
criterion it is a normal local domain. The successively monic
equations form a regular sequence, so the Gorenstein property is
preserved.
\end{proof}

\section{A Gorenstein double cover}
The canonical module \(\omega\) of \(R\) is rank-one reflexive and
maximal Cohen--Macaulay, and is a line bundle on its punctured
spectrum. Put \(J_0=\Hom_R(\omega\otimes_R\omega,R)\).
For \(\theta\in\m_RJ_0\), give \(A=R\oplus\omega\) the product
\[
 (r,w)(s,v)=(rs+\theta(w\otimes v),rv+sw).
\]
Over the fraction field this is a quadratic algebra \(t^2=f\);
torsion freeness gives associativity and commutativity over \(R\).
The odd summand in the closed fibre squares to zero. Hence \(A\)
is local with residue field \(k\) and is Cohen--Macaulay because
it is so as an \(R\)-module.

In a local frame of \(\omega\), let \(f\) be the coefficient of
\(\theta\). Frame changes multiply \(f\) by a square unit.
In odd characteristic use \((f,df)\), a first jet, and in
characteristic two use \(df\). These are sections of bundles of
rank \(d+1\) and \(d\), respectively, because the transitions
are \((f,df)\mapsto(vf,vdf+f\,dv)\) and, for square units in
characteristic two, \(df\mapsto v\,df\). Take generators of
\(\m_RJ_0\) and their products by functions whose differentials
generate the base cotangent module. At each punctured point
some generator is a unit in the chosen frame; the Leibniz
rule then makes this list span the relevant bundle. The
selection argument with \(Q=p\) yields one \(\theta\) with
nowhere-zero jet or differential, because formation of these
columns commutes with combining them with \(p\)-th-power
coefficients. Hence \(t^2-f=0\) is smooth off the closed point:
in odd characteristic, use \(2t\,dt\) for \(t\ne0\) and \(df\ne0\)
for \(t=f=0\); in characteristic two use \(df\) at every point.
Serre's criterion gives a normal local domain.

By finite canonical duality,
\(\omega_A=\Hom_R(A,\omega)\); also \(\End_R(\omega)=R\)
by the height-one description and normality. The pairing obtained
by projecting \(ab\) onto \(\omega\) identifies
\(A\simeq\Hom_R(A,\omega)\) as an \(A\)-module: it exchanges the
two direct summands by their natural multiplication pairing.
Thus \(A\) is Gorenstein (compare the related canonical-ideal
construction in \cite{danna}). Equation \eqref{eq:rank} gives
\(\HK(IA;A)=2H/\ell\).

Apply Lemma~\ref{lem:shift} to \(A\) with the five displayed
generators of \(I\), choosing \(Q\) sufficiently large that
\(\m_A^{[Q]}\subseteq\m_AIA\). Then \(s=5,d=4\), and the
Gorenstein normal local domain obtained has
\[
 \HK(T)=\frac{2Q}{\ell}\,H .
\]
It is geometrically normal and integral: each finite algebraic
extension of the perfect ground field is separable, so its base
change is \'{e}tale and preserves normality. The resulting ring
is local since it is finite over \(T\) and the closed fibre is
the extended field. It is therefore a domain, and the directed
union over the finite extensions remains normal and integral.
Both formulas from the two constructions have the required
positive rational coefficient of \(\log r\), which is
transcendental by Hermite--Lindemann. In particular the
Gorenstein example is indeed singular at its closed point,
since a regular local ring has multiplicity one.
This proves Theorem~\ref{main}.

\medskip\noindent AI assistance was used.
\end{document}